\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}

\usepackage[hmargin=1.16in,top=1.12in,bottom=1.12in,headheight=15pt,headsep=20pt,footskip=30pt]{geometry}
\usepackage{microtype,booktabs,fancyhdr,tikz,titlesec}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{pdfauthor={Batu Tunc},
  pdftitle={Optimal bilinear rank and fast circuits for thin matrix products},
  pdfsubject={Algebraic complexity, rectangular matrix multiplication and tensor rank}}
\titleformat{\section}{\centering\large\scshape}{\thesection.}{.48em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{17pt plus 4pt minus 2pt}{8pt plus 1pt}
\titlespacing*{\subsection}{0pt}{13pt plus 2pt minus 2pt}{5pt}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\MM}[3]{\langle #1,#2,#3\rangle}
\newcommand{\rank}{\mathop{\mathrm{R}}\nolimits}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\sto}{\rightsquigarrow}
\newcommand{\restr}{\preceq}

\newcommand{\OO}{\mathsf O}
\newcommand{\II}{\mathsf I}
\newcommand{\LL}{\mathsf L}
\newcommand{\RR}{\mathsf R}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\opening}[1]{\par\medskip\noindent\emph{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{21}{25}\selectfont Optimal bilinear rank and fast circuits\\[2pt]
for thin matrix products\par}
\vspace{13pt}
{\large\scshape Batu Tunc\par}
\vspace{6pt}
{\small 16 December 2026\par}
\end{center}
\vspace{5pt}
\begin{list}{}{\leftmargin=2em\rightmargin=2em\topsep=0pt\parsep=0pt}
\item\small\textsc{Abstract.}
Multiplication of an $m\times n$ matrix by an $n\times w$ matrix
has bilinear rank $\Theta_\delta(mn)$ over every nonzero commutative
ring with identity when $m,n>1$, $w\ge1$ and $\log_m w+\log_n w\le\delta<1$.
For $m=n=N$ this gives quadratic rank for every width $w\le N^\alpha$
with fixed $0\le\alpha<1/2$. One integer circuit per shape works over
all rings with identity. By controlling the linear map on the largest
leg through a sequence of polynomial products, we bound the total
number of arithmetic gates by $O_\delta(mn\log(2w))$, counting each
fixed integer scaling as one gate. The same bound holds with $w$ as
the inner dimension. In that case, grouping rows over a fixed finite
ring gives word circuits with $O(mn)$ gates and individual lane
transfers. Lean 4 verifies the main rank and circuit bounds.
\end{list}

\section{Introduction}
Each entry of an $m\times n$ matrix contributes to $w$ different output entries
when it is multiplied by an $n\times w$ matrix. How large can $w$ be if the
number of products of linear forms is to stay proportional to $mn$?
This question concerns a factor that disappears when one takes an exponent.
For instance, both $N^2$ and $N^2\log N$ have exponent two.

Dimensions are positive integers and rings have identity. Write
$[k]=\{0,\ldots,k-1\}$. A formula of length $R$ for matrices $U,V$ has
coefficient arrays $a,b,c$ such that
\begin{equation}\label{eq:formula}
 (UV)_{ik}=\sum_{\nu\in[R]} c_{ik,\nu}
 \left(\sum_{i',j} a_{\nu,i'j}U_{i'j}\right)
 \left(\sum_{j',k'} b_{\nu,j'k'}V_{j'k'}\right).
\end{equation}
We require equality of coefficients. An integer coefficient acts by repeated
addition and additive inversion. The length counts the displayed products
of a left form and a right form. Linear operations are free in this measure.

\begin{theorem}[Uniform integral bound]\label{thm:main}
For every real $\delta<1$ there is an integer $C_\delta$ such that
\begin{equation}\label{eq:log}
 m,n>1,\qquad w\ge1,\qquad \frac{\log w}{\log m}+\frac{\log w}{\log n}\le\delta
\end{equation}
imply the existence of an integer formula \eqref{eq:formula} of length at
most $C_\delta mn$. In particular, over every nonzero commutative ring $R$,
\[
 mn\ \le\ \rank_R\MM{m}{n}{w}\ \le\ C_\delta mn ,
\]
where $\rank_R$ denotes ordinary tensor rank for matrix multiplication.
\end{theorem}
\begin{corollary}[Power dimensions]\label{cor:powers}
Fix $x,y>0$ and $z\ge0$ with $z(x+y)<xy$. Then the dimensions
$(\lceil N^x\rceil,\lceil N^y\rceil,\lceil N^z\rceil)$ admit integer
formulas of length $O_{x,y,z}(N^{x+y})$.
In particular, for every fixed $0\le\alpha<1/2$, multiplying an $N\times N$
matrix by a matrix of width at most $N^\alpha$ takes $O_\alpha(N^2)$
bilinear products, including at $N=1$.
\end{corollary}

Our second result counts the operations that prepare and combine the
forms as well. A linear gate is a binary addition or multiplication
by a fixed integer. Zero, copying and discarding a value are free.

\begin{theorem}[Arithmetic cost]\label{thm:arithmetic}
Under \eqref{eq:log}, each of $\MM{m}{n}{w}$ and $\MM{m}{w}{n}$ admits
a single circuit for all rings with identity, with
\[
 O_\delta(mn)\ \text{ordered products of two input-dependent forms},
 \qquad O_\delta(mn\log(2w))\ \text{gates in total}.
\]
Only the linear map on the leg of size $mn$ needs the logarithmic
factor. The other two linear maps take $O_\delta(mn)$ gates each.
The same conclusions hold for $m=n=N\ge1$ and $1\le w\le N^\alpha$
at any fixed $0\le\alpha<1/2$, with constants depending on $\alpha$.
\end{theorem}

For $m=n=N>1$ and $w=\lfloor N^{0.49}\rfloor$, one may take
$\delta=0.98$. For $(m,n,w)=(N^2,N,\lfloor N^{0.65}\rfloor)$ one may take
$\delta=0.975$. A constant can grow very quickly as $\delta$ approaches one.
The result leaves the boundary $z(x+y)=xy$ open.

The lower bound follows by flattening on the first leg. Fix one of the $w$
columns. For each $(i,j)$, the right coordinate $(j,0)$ and output
coordinate $(i,0)$ select the unit vector at $(i,j)$ on the first leg.
The resulting submatrix is the identity of size $mn$. Over a nonzero
commutative ring one may also reduce modulo a maximal ideal before taking
this matrix rank. The integer coefficient identity holds for every
biadditive pairing of abelian groups. Taking that pairing to be multiplication
gives \eqref{eq:formula} in the indicated order, including for blocks that
do not commute.

\subsection{Context}
Coppersmith's construction \cite{cop} gives $O(N^2\log^2 N)$ rank at the
width exponent $\alpha_0=2/(5\log_2 5)$ over sufficiently large fields.
K.~Lee \cite{lee} removed the logarithmic loss over every field for
fixed $\alpha<\alpha_0\simeq0.17227$. We use the fixed-weight identity
and parameter estimates of that work for an auxiliary product.
Theorem~\ref{thm:main} extends the constant-factor rank bound to the strict
range below $1/2$, treats asymmetric shapes and gives integer coefficients.

The threshold itself comes from prior results on exponents. Following
the polynomial-product approach of OpenAI \cite{oai}, Uzna\'nski \cite{uz}
and Amanov, van den Berg and Zuiddam \cite{avz} obtained the exponent
$x+y$ in the region $z(x+y)\le xy$. Vassilevska Williams \cite{vw} gives
matching exponent lower bounds, using \cite{oailower}. This places the
strict range in context. Our proof uses no lower bound beyond flattening.
An exponent statement alone allows a factor $N^{o(1)}$ that can grow without
bound. Our question is whether a constant suffices.

The proof uses shared tensor legs as in \cite{oai,li}, a translated
interpolation construction related to L\"u \cite{lu}, and a variant of
Pass's polynomial packing \cite{pass}. Related work on integral descent
for asymptotic tensor rank includes \cite{sheshadri}. For total arithmetic cost,
Majdoddin \cite{majd} gives polylogarithmic overhead in certain
characteristics, including width exponent $1/4$ in characteristic two.
The \textit{Sparse counting} project \cite{sparse} gives an
$N^2(\log N)^{O_\alpha(1)}$ circuit for the thin inner dimension over
all commutative rings, counting the generation of constants. It too
uses two coprime scales. Theorem~\ref{thm:arithmetic} gives a single
logarithm for every fixed exponent in the strict range, in a model
that charges one gate per fixed integer scaling regardless of bit length.

R.~Williams \cite{rrw} gives deterministic time
$N^2(\log N)^{O_\alpha(1)}$ on a word RAM for presented finite fields
of polynomial size. Our word bounds in Section~\ref{sec:packed}
concern circuit size over fixed finite rings and a family of residue
rings used for counting. Circuit construction, bit complexity and
machine running time lie outside these bounds.

\subsection{Why keep track of just one leg?}
We call the three legs of a tensor $X,Y,Z$. In \eqref{eq:formula}
they correspond to $U,V$ and the output. We must retain essentially
every coordinate on $X$ throughout the construction. The index of size $w$
appears on $Y$ and $Z$ only. We will tolerate arbitrarily small
exponential losses on that index and compensate for them by tensoring
with a very thin product.

Two operations require special care. A shared $Y$ input normally couples
many blocks. We translate addresses so that each block can independently
recover the part it needs. The correction uses a short list of functions of
the block label. A shared $X$ input requires a different solution. Its
encoder must have constant expansion. We use a grid and place many base-ring
symbols in each extension-ring symbol. To keep a constant fraction of the
large coordinates in a triangular splitting, we select a band of weights
and cancel precisely the errors that can occur there. The resulting
rules can be combined using a finite schedule of polynomial products.

To control arithmetic cost, we implement the grid encoder by cyclic
shifts and additions. We then take a fixed number of tensor factors
and reserve a matrix-vector product for the last factor. Its row
and column dimensions absorb even dense linear work on $Y$ and $Z$.
For the word circuits we group several rows into independent lanes
and apply the arithmetic theorem to the smaller shape.

\section{An exact calculus of restrictions}\label{sec:calc}
Unless stated otherwise the coefficient ring is a nonzero commutative ring.
Write $T\restr S$ if $T$ is obtained by applying a linear map on each leg of
$S$, or equivalently by substituting linear forms into its trilinear form.
We identify tensors related by restrictions in both directions. Juxtaposition
means tensor product, with corresponding legs grouped. This product
commutes up to reindexing. We write $\bigoplus$ for a direct sum on all
three legs.

Use the following four tensors, where each sum has $h$ terms.
\[
\begin{array}{ll}
D(h)=\sum_i X_iY_iZ_i, & A(h)=\sum_i X_iY_iZ_*,\\
B(h)=\sum_i X_iY_*Z_i, & C(h)=\sum_i X_*Y_iZ_i.
\end{array}
\]
For each letter, products multiply the argument. Each tensor at $h=1$
is the identity. Increasing a dimension is allowed on the source side.
We have
\begin{equation}\label{eq:basic}
 \MM{m}{n}{w}=B(m)A(n)C(w),\qquad
 A(h),B(h)\restr D(h),\qquad D(h)\restr B(h)C(h).
\end{equation}
The last restriction retains only the equal index pairs on $Z$.
A formula of length $k$ is a restriction of $D(k)$. The factor $D(k)$
gives $k$ independent copies of any tensor it multiplies. The factor
$C(k)$ gives $k$ copies with a common $X$. In particular, a sum of $k$
pairs of substitutions on $Y,Z$ with the same action on $X$ costs one
factor $C(k)$. Each pair uses its own copy with that shared $X$.

Put $H(v)=D(v)A(v)B(v)C(v)$. The next definition makes the cost of a
temporary auxiliary tensor explicit.
\begin{definition}\label{def:flow}
Write $S\sto T$ if for every $\varepsilon>0$ there are constants $K,G\ge1$
such that for all sufficiently large integers $N$ there exist positive
integers $v\le G^N$ and $u\le 2^{\varepsilon N}$ with
\begin{equation}\label{eq:flow}
 T^N H(v)\ \restr\ S^N H(v)D(K)C(u).
\end{equation}
When a class of coefficient rings or a choice of interpolation nodes is
specified, $K,G$ and the threshold for $N$ are uniform over the class.
\end{definition}

The arrow points from the available tensor to the desired tensor.
We work with rings in which either $2$ or $3$ is a unit. For a given
construction we may require a fixed number of elements with pairwise
invertible differences. Section~\ref{sec:finish} removes both requirements.

\begin{lemma}[Composition and cancellation]\label{lem:calculus}
An exact restriction $T\restr S$ implies $S\sto T$. Arrows compose,
can be tensored, and are preserved by exchanging $Y,Z$. A common
positive factor of type $A,B,C$ or $D$ may be cancelled from the two
ends of an arrow.
\end{lemma}
\begin{proof}
Use tensor powers for an exact restriction. For composition use
$\varepsilon/2$ for each arrow, carrying along the unused auxiliary
factor. Multiply the two values of $K$, of $G$ and of $u$, and use
$H(v)H(v')=H(vv')$. Tensoring with an unchanged factor is immediate,
which also proves the product rule. Exchanging $Y,Z$ exchanges $A,B$
and fixes $D,C,H$. For cancellation, if $SF\sto TF$ and $FF'=H(r)$,
tensor the witnessing restriction by $(F')^N$. Its new auxiliary factor
is $H(vr^N)$, still of the required size. Each factor in the statement
has such a complement.
\end{proof}

We will describe a rule $S C(a)\sto T C(b)$ by its gain $b/a$.
This is shorthand for integer inequalities. If $d/c\le b/a$ and
$a,c>0$, then $S C(c)\sto T C(d)$ by tensoring, using $ad\le bc$,
and cancelling $C(a)$. Gains multiply under composition, with the same
convention for $A$ and $B$. This argument never cancels a tensor under
an ordinary restriction.
\section{An integral auxiliary product}\label{sec:aux}

\begin{lemma}\label{lem:aux}
There is an absolute integer $E$ such that for all $L\ge1$ and
$1\le W\le L$,
\[
 \MM{L^{16}}{L^{16}}{W}\ \restr\ D(E L^{32})\qquad\text{over }\Z .
\]
\end{lemma}

\begin{proof}
We recall the required special case of the fixed-weight construction of
K.~Lee \cite[Lemma 5.1]{lee}, based on Sch\"onhage \cite{sch}.
For integers $0\le m\le M$, take inner indices $j\in[3]^M$ of Hamming
weight $m$. Their number is $J_0=\binom Mm2^m$. The available row and
column indices for $j$ are
\[
 I_j=\{i\in[2]^M:\operatorname{supp}i\subseteq\operatorname{supp}j\},
 \qquad
 K_j=\{k\in[2]^M:\wt(k)=b,\ \operatorname{supp}k\cap
                    \operatorname{supp}j=\varnothing\}.
\]
Thus $\card{I_j}=2^m$ and $\card{K_j}=\binom{M-m}b$. The sparse tensor
\begin{equation}\label{eq:sparse}
 \sum_{j}\sum_{i\in I_j,\ k\in K_j} X_{ij}Y_{jk}Z_{ik}
\end{equation}
has an integer decomposition of length
$P=\sum_{\ell=m}^{M}\binom M\ell 4^\ell$.
For clarity, the five local summands used here are
\begin{align*}
 &-X_{00}(Y_{10}+Y_{20})(Z_{00}+Z_{10}),\\
 &(X_{00}+X_{01})(Y_{10}+Y_{00})Z_{00},\qquad
 (X_{00}+X_{02})Y_{20}(Z_{00}-Z_{01}),\\
 &(X_{00}+X_{11})(Y_{10}-Y_{01})Z_{10},\qquad
 (X_{00}+X_{12})(Y_{20}+Y_{01})(Z_{10}+Z_{01}).
\end{align*}
Take the $M$-fold tensor power of their sum and impose the supports in
\eqref{eq:sparse}. The local expansion has the desired six terms plus
terms for which either the $Y$ inner support shrinks relative to $X$,
or, with equal inner supports, the $Z$ column support grows relative to
$Y$. Equal weights eliminate those terms. Fewer than $m$ choices from
the last four summands cannot contribute, proving the length bound.

We replace the dense field-dependent extraction by two choices of labels.
Identify binary words with vectors over $\F_2$ solely for indexing.
A uniformly random linear map to $\F_2^{m-1}$ is onto on $I_j$ with
probability at least $1/2$ when $m\ge1$. Indeed each nonzero functional
on the target vanishes on the image with probability $2^{-m}$, and
there are $2^{m-1}-1$ such functionals. Keep a set of at least $J_0/2$
good $j$ for a single map $f$.

Independently color each possible column index with one of $k_0$ colors
uniformly, where $2k_0^2\le\binom{M-m}b$. For a fixed $j$ the chance
of missing some color is at most
\[
 k_0(1-1/k_0)^{\card{K_j}}\le k_0\exp(-2k_0)<1/2 .
\]
There is a coloring $g$ leaving $J\ge J_0/4$ indices on which both
maps are onto. For each retained $j$ pick one preimage of every row
label and every column color. Keep just those $X$ and $Y$ coordinates,
and substitute $Z'_{f(i),g(k)}$ for $Z_{ik}$. The labels of the output
are independent of $j$, so this gives
$\MM{2^{m-1}}{J}{k_0}\restr D(P)$ using integer maps.
In particular, no division by two was used in the coefficient ring.

Here is one elementary choice of parameters. Take $M=6a$, $m=5a$,
$b=\lfloor a/2\rfloor$ and $P_a=\binom{6a}a4^{5a}$. Successive summands
in the tail defining $P$ have ratio at most $4/5$. Thus $P\le5P_a$ and
$2^{m-1}J\ge P_a/8$. The smallest $a\ge1$ with $P_a\ge L^{16}$ satisfies
$P_a=O(L^{16})$, since $P_{a+1}/P_a$ is bounded by the factorial formula.
The binomial theorem, with success probability $1/6$, gives
\[
 P_a\le\left(4^5\,6^6/5^5\right)^a\le 2^{14a}.
\]
Consequently $\binom ab\ge 2^a/(a+1)$ is eventually larger than $8L$
as $L$ grows, since $a\ge(16/14)\log_2 L$ and $a=O(\log L)$.
We can take $k_0=\lceil\sqrt L\rceil$. Tensor with the transposed
formula interchanging the first two dimensions. This squares the rank
bound and gives dimensions $2^{m-1}J,2^{m-1}J,k_0^2$. At most eight
tiles on each of the first two sides suffice. The finitely many smaller
$L$ are covered by increasing $E$.
\end{proof}
The formal proof uses Lee's existing parameter lemma at exponent $1/8$,
with a constant amount of tiling on all three axes. The calculation above
gives the same auxiliary bound directly.
\section{Separating blocks with a common leg}\label{sec:sep}
Let $(P_h)_{h\in[M]}$ be tensors. In $\Sigma_Y(P_h)$, the $Y$ variables
are common and the other two legs have disjoint blocks, so its form is
$\sum_h P_h(X_h,Y,Z_h)$. Define $\Sigma_X$ by interchanging $X,Y$.
The goal is to replace a shared input with independent ones. New copies
on the two unshared legs must pay for this change.

Throughout this section fix $q\in\{2,3\}$ whose image in the ring $R$ is
a unit. All size estimates below are uniform in this choice and in $R$.
For $p=q^{v+1}$ put $\tau=q^v\bmod p$. Each nonzero $a$ in $\Z/p\Z$
has a multiple equal to $\tau$, since $\gcd(a,p)$ divides $q^v$.
We use this elementary observation twice.

\subsection{A shared \texorpdfstring{$Y$}{Y} input}
\begin{lemma}[Packets]\label{lem:packet}
Fix $m\ge1$ and $\eta>0$. For all sufficiently large $N$, put $M=m^N$.
There exist positive $Q,T,W$ and linear maps such that
\begin{align}
 \bigoplus_{h\in[M]} P_h B(T)
   &\restr D(QT)\,\Sigma_Y(P_h)\,C(W),\label{eq:packet}\\
 Q&=O_{m,\eta}(1),\qquad M\le T\le 2^{\eta N}M,\qquad W\le 2^{\eta N}.
 \nonumber
\end{align}
Any subset of the $M$ labels can be used, with the same parameters and
with both sums restricted to that subset.
\end{lemma}

\begin{proof}
We first describe the linear maps required. At every address $x\in[T]$
of each of $Q$ arrays store a packet of $W$ linear combinations of $M$
messages. For every requested label $h$ there must be a permutation
$\pi_{h,s}$ of the addresses in array $s$, and weights $d_{h,x,s,j}$,
such that the encoding coefficients $e_{s,x,j,g}$ obey
\begin{equation}\label{eq:access}
 \sum_{s,j}d_{h,x,s,j}\,e_{s,\pi_{h,s}(x),j,g}=[h=g]
 \quad\text{for all }h,x,g.
\end{equation}
Here and below brackets around a condition denote its indicator.
To see why this suffices, encode the independent $Y_g$ as the packets,
coordinate by coordinate. In copy $(s,\pi_{h,s}(x))$ of the shared
sum, use $X_{h,x}$ in block $h$ and put $d_{h,x,s,j}Z_{h,x}$ on its
$j$-th $Z$ slot. For fixed $s,h$ the permutation assigns every copy
once. Summation now gives \eqref{eq:packet} by \eqref{eq:access}.

\opening{Labels and translations}
Choose a large fixed $b$ and put $D_0=2^b$. Assign labels distinct words
$g\in[D_0]^\ell$, where $\ell=\lceil\log_{D_0}M\rceil$.
For the requested word $h$ let $h_{ij}\in\{0,1\}$ be bit $j$ of $h_i$
and define the integer scores
\[
 \sigma_j(h,g)=\sum_i h_{ij}g_i,\qquad
 \nu(g)=\sum_i g_i^2 .
\]
If all $\sigma_j(h,g)=\sigma_j(h,h)$ and $\nu(g)=\nu(h)$, then $g=h$.
Indeed, summing the scores with weights $2^j$ gives
$\sum_i h_i g_i=\nu(h)$, so $\sum_i(h_i-g_i)^2=0$ over the integers.
This reasoning is valid even when the coefficient ring has characteristic two.

Let $p$ be the first power of $q$ strictly larger than $b^2D_0$.
Use $s\in(\Z/p\Z)^b$ for the array and $x\in(\Z/p\Z)^\ell$ for the
address. Define a translation by
\[
  \pi_{h,s}(x)_i=x_i+\sum_j h_{ij}s_j.
\]
At an address $y$ the packet records the residue $y\cdot g\bmod p$
as an indicator vector. It will also record other functions of $g$.
For the residue coordinate $u$ of a packet read at $y=\pi_{h,s}(x)$
use weight $p^{-b}\psi(u-y\cdot h)$ with
$\psi(t)=[t=0]-[t=\tau]$. The total weight for message $g$ is
\[
 p^{-b}\sum_s\psi\left(x\cdot(g-h)+
      \sum_j s_j\big(\sigma_j(h,g)-\sigma_j(h,h)\big)\right).
\]
If any slope is nonzero modulo $p$, translating that component of $s$
by a suitable multiple makes the argument increase by $\tau$. This
pairs the zeros with the hits at $\tau$, giving total weight zero.
For $g=h$ the weight is one. It remains to reject $g\ne h$ for which
all scores agree modulo $p$.

\opening{Eliminating the residue ambiguity}
Set $d=\lfloor\ell D_0/p\rfloor$. For a prescribed integer $a$
in $[0,\ell D_0]$ there is a linear combination
$f(x)=\sum_{k=0}^d c_k\binom{x}{k}$ over $R$ which on
$0\le x\le\ell D_0$, $x\equiv a\pmod p$, takes the value $[x=a]$.
To verify this, the step-$p$ difference satisfies
\[
 \binom{x+p}{k+1}-\binom{x}{k+1}
   =p\binom{x}{k}+\sum_{i<k}\binom{p}{k+1-i}\binom{x}{i}.
\]
It therefore maps the span through order $k+1$ onto the span through
order $k$. Induct on the length of the table by interpolating first
differences and then choosing the initial value. There are at most
$d+1$ entries on the progression. All binomial coefficients are computed
on integers before mapping to $R$.

Use this construction for $a=\sigma_j(h,h)$ at each bit. Multiply the
resulting $b$ tests, evaluated at $\sigma_j(h,g)$, by $[\nu(g)=\nu(h)]$.
On the remaining labels this product equals $[g=h]$.
Vandermonde's identity expresses $\binom{\sigma_j(h,g)}k$ as a sum of
functions each depending on at most $k$ letters of $g$. Thus, before the
norm test, the product lies in the span of indicators specifying the
values of at most $bd$ letters. A common list of these indicators uses
at most $2^\ell D_0^{bd}$ coordinates. Use the tensor product of the
residue indicators, the norm indicators and this list for the packet.
The decoder uses the product of the residue weight and the coefficients
of the remaining tests. This proves \eqref{eq:access} with
\[
 Q=p^b,\qquad T=p^\ell,\qquad
 W\le p(\ell D_0^2+1)2^\ell D_0^{bd}.
\]

\opening{Rate}
We have $p\le3b^2D_0$, $bd\le\ell/b$ and
$\ell\le1+N\log_2(m)/b$. Hence
\[
 \log_2 W\le 2\ell+O_b(\log(N+2)),\qquad
 \log_2(T/M)\le b+\ell\log_2(3b^2).
\]
First fix $b$ large enough and then take $N$ sufficiently large. The
same estimates apply to the one-label case using a trivial code.
\end{proof}

\subsection{Interpolation over a ring}
\begin{lemma}\label{lem:roots}
For every $d\ge1$ there is a finite free extension $S$ of $R$ of rank
$L$, with $d\le 2L$ and $L\le 3d$, containing $d$ elements with pairwise
unit differences. A basis can be chosen to include $1$.
\end{lemma}
\begin{proof}
Take $v=\lfloor\log_q d\rfloor$, $p=q^{v+1}$, $b=q^v$ and set
\[
 S=R[u]/(1+u^b+\cdots+u^{(q-1)b}).
\]
The defining polynomial is monic of degree $L=(q-1)b$, giving the
claims about rank and basis. Write $a$ for the class of $u$. Then
$a^p=1$. Moreover $a^b-1$ divides
$\sum_{i=0}^{q-1}(1-a^{bi})=q$, so is a unit. For $0<k<p$ choose
$r\ge0$ with $kr\equiv b\pmod p$. It follows that $a^k-1$ divides
$a^b-1$. The first $d$ powers of $a$, beginning with one, are the
desired nodes.
\end{proof}

For nodes $u_0,\ldots,u_{D-1}$ with unit differences the usual Lagrange
polynomials $L_i(U)=\prod_{j\ne i}(U-u_j)/(u_i-u_j)$ have unit leading
coefficients and satisfy
\begin{equation}\label{eq:interpolation}
 \sum_i u_i^k [U^j]L_i(U)=[j=k]\qquad(0\le k<D).
\end{equation}
Indeed, a polynomial of degree less than $D$ vanishing on these nodes is
zero. After removing one monic factor $U-u_i$, the quotient still vanishes
at the other nodes by invertibility. This proves uniqueness and hence the
interpolation identity over rings with zero divisors as well.

\subsection{A shared \texorpdfstring{$X$}{X} input}
\begin{lemma}[Scalar slots]\label{lem:scalar}
Fix $m\ge1$ and $\eta>0$. If $m^N/(N+1)^2\le M\le m^N$, for all sufficiently
large $N$ there are positive $R_0,T,W$ such that
\begin{align}
 \bigoplus_{h\in[M]} P_h C(T)
   &\restr D(R_0)\,\Sigma_X(P_h)\,C(W),\label{eq:scalar}\\
 R_0&\le K M,\qquad W\le2^{\eta N},\qquad
 \lceil m^N/T\rceil\le2^{\eta N},\nonumber
\end{align}
where $K$ depends only on $m,\eta$.
\end{lemma}
\begin{proof}
Use locations $i\in[R_0]$ and slots $j\in[W]$. Write $e_{ig}$
for the coefficient of message $g$ at location $i$. It suffices to find
coefficients $a,b$ satisfying
\begin{equation}\label{eq:grid}
 \sum_{i,j}e_{ig}\,a_{hxi j}\,b_{hyi j}=[h=g][x=y],
 \qquad x,y\in[T],\quad h,g\in[M].
\end{equation}
Indeed, in copy $i$ use $\sum_g e_{ig}X_g$ as the common input. For
each block $h$, use the indicated forms on $Y_{h,x}$ and $Z_{h,y}$ at
slot $j$. The equality in \eqref{eq:grid} gives the claimed restriction.

\opening{One coordinate}
Choose a large fixed integer $\ell$ and
$d=\lceil M^{1/(\ell+1)}\rceil$. Apply Lemma~\ref{lem:roots} with $2d$
nodes, so $d\le L\le6d$. Denote by $L_g$ the Lagrange polynomials on
the first $d$ nodes and by $L'_i$ those on all $2d$ nodes, where the prime
distinguishes the two grids. Over $S$ use
\[
 e_{ig}=L_g(u_i),\qquad
 a_{hxi}=(u_i-u_h)^x,\qquad
 b_{hyi}=[U^y]L'_i(U+u_h).
\]
For $x,y<d$, interpolation of $L_g(U)(U-u_h)^x$ gives
\[
 \sum_i e_{ig}a_{hxi}b_{hyi}
  =[U^y]L_g(U+u_h)U^x .
\]
The right side is zero for $y<x$ and equals $[g=h]$ for $y=x$.

\opening{Eliminating the strict inequalities}
Tensor the identity over $\ell$ coordinates. Restrict the two indices
$x,y\in[d]^\ell$ to the same largest layer of fixed coordinate sum. Its
size $T$ is at least $d^\ell/(\ell d+1)$. Distinct words in this layer
have a coordinate with $y_j<x_j$. Thus the product identity is exact,
with $d^\ell$ messages and $(2d)^\ell$ locations over $S$.

\opening{Packing the extension}
Let $B_1,\ldots,B_L$ be a basis of $S$ over $R$ and let $\pi_j$ denote
coordinate $j$. At each message $g$ put $L$ independent base symbols,
one on each $B_k$. For the expanded message $(g,k)$, location $(i,r)$
has encoding coefficient $\pi_r(e_{ig}B_k)$. To recover $(h,s)$ take
the two other coefficients in slot $j$ to be
\[
 \pi_j(a_{hxi}),\qquad \pi_s(B_r B_j b_{hyi}).
\]
Summing over $r,j$ gives $\pi_s(e_{ig}B_k a_{hxi}b_{hyi})$ by expansion
in the basis. Summing over $i$ now supplies the additional $[s=k]$.
This gives \eqref{eq:grid} with $W=L$ and $R_0=L(2d)^\ell$.
There are $Ld^\ell\ge M$ messages. Unused messages may be set to zero.

Finally $d^{\ell+1}\le 2^{\ell+1}M$, so $R_0=O_\ell(M)$.
The losses are bounded by
\[
 W\le 6d,\qquad m^N/T\le (N+1)^2 L(\ell d+1)
          =O_\ell((N+1)^2d^2).
\]
Since $d\le2m^{N/(\ell+1)}$, choosing $\ell$ large and then $N$ large
proves the assertion.
\end{proof}
\section{From triangular blocks to exact restrictions}\label{sec:pairs}
Consider two tensors $S_1,S_2$ with a shared leg in each, and with
$k$ blocks on the other two legs. We label both rows and columns of
blocks by the same alphabet $\mathcal A$ of size $k$. A flag
$f\colon\mathcal A\to\{0,1\}$ specifies two diagonal shapes $P,Q$.
Use zero padding to make their ambient dimensions common. The first
tensor has $P$ on a flag-one diagonal block and $Q$ on a flag-zero
diagonal block. Its only permitted off-diagonal blocks have row flag
one and column flag zero. In $S_2$ both the diagonal roles and the
direction of the permitted errors are reversed, as in
Figure~\ref{fig:blocks}. Write the row leg first among the unshared legs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.12cm,y=0.72cm,every node/.style={font=\small}]
\foreach \xx/\lab in {0/1,4/2}{
 \begin{scope}[shift={(\xx,0)}]
 \fill[black!15] (0,1) rectangle (1,2);
 \fill[black!15] (1,0) rectangle (2,1);
 \ifnum\lab=1
  \fill[black!5] (1,1) rectangle (2,2);
  \node at (.5,1.5) {$P$}; \node at (1.5,.5) {$Q$};
  \node[black] at (1.5,1.5) {$*$}; \node at (.5,.5) {$0$};
 \else
  \fill[black!5] (0,0) rectangle (1,1);
  \node at (.5,1.5) {$Q$}; \node at (1.5,.5) {$P$};
  \node at (1.5,1.5) {$0$}; \node[black] at (.5,.5) {$*$};
 \fi
 \draw[black,thin] (0,0) grid (2,2);
 \node[above,black] at (.5,2) {$1$}; \node[above,black] at (1.5,2) {$0$};
 \node[left,black] at (0,1.5) {$1$}; \node[left,black] at (0,.5) {$0$};
 \node at (1,-.52) {$S_{\lab}$};
 \end{scope}
}
\end{tikzpicture}
\caption{Blocks grouped by flag. The shaded diagonal groups are themselves
block diagonal by label. The stars can be arbitrary.}
\label{fig:blocks}
\end{figure}

For the shared-$Y$ case the row leg is $X$. Say that a tensor has
\emph{coordinate columns on $X$} if for each $X$ index $i$ some pair
of coordinates on $Y,Z$ gives precisely the $i$-th unit vector on $X$.
For the shared-$X$ case take the row leg to be $Y$.

\begin{proposition}[Paired splittings]\label{prop:pairs}
For fixed finite shapes and labels the following rules hold uniformly.
\begin{align}
 S_1S_2&\sto PQ\,B(k^2)
    &&\text{if $Y$ is shared and both shapes have coordinate columns on $X$,}
        \label{eq:pairY}\\
 S_1S_2&\sto PQ\,C(k^2)
    &&\text{if $X$ is shared.}\label{eq:pairX}
\end{align}
In the first rule both diagonal shapes have the same $X$ dimension.
\end{proposition}

\begin{proof}
In an $N$-th power, a label word $u$ has weight
$\sum_i f(u_i)$. A nonzero block in the first power has row weight at
least its column weight. Their difference counts the unequal positions,
since the two flags must then be one and zero respectively. The second
power has the opposite inequality. Select a common set $\mathcal S$
of words for all four label indices and use the sectors indexed by
$(u,v)\in\mathcal S^2$. Write $s=\card{\mathcal S}^2$ and $M=k^{2N}$.

\opening{Shared $X$}
Choose the largest layer of exactly equal weight. Then
$M/(N+1)^2\le s\le M$ and every error vanishes. In each surviving joint
block the number of $P$ factors is
$\wt(u)+N-\wt(v)=N$, and there are equally many $Q$ factors.
Apply Lemma~\ref{lem:scalar} with $m=k^2$ to the shared sum, and then
permute factors separately in each independent block. We obtain
\[
 D(s)(PQ)^N C(T)\restr D(R_0)(S_1S_2)^N C(W).
\]
The order matters here. A sector-dependent permutation of the shared leg
becomes available only after the separation. Since $R_0\le Ks$, put
$h=\lceil M/T\rceil$ and spend $C(h)$ to supply $C(M)$. The cost $Wh$
is at most $2^{\varepsilon N}$ upon choosing $\eta<\varepsilon/2$.
The common factor is $D(s)$, which can be completed to $H(s)$ on both
sides. We have $s\le k^{2N}$, as required in \eqref{eq:flow}.

\opening{Shared $Y$}
A single layer could lose a polynomial factor in the large index.
Instead fix a small $\rho>0$ and put $d=\lfloor\rho N\rfloor$. Split
the weights $0,\ldots,N$ into consecutive intervals of width at most
$d$ and use all the words in the most populated interval. With a
constant $L_0=L_0(\rho)$ we have
\[
 s\le M\le L_0s .
\]
On this band at most $d$ positions in a nonzero block can be errors.
We show how to remove them without making any additional copies on $X$.

Consider a local error of $S_1$ from a flag-one row $u$ and a flag-zero
column $v$. A column with label $u$ has no errors. For any internal
coordinate $i$ on the $X$ leg of row $u$, choose coordinates
$(y_0,z_0)$ in the diagonal block giving the unit vector at $i$.
Selecting $y_0$ and $(u,z_0)$ in $S_1$ gives the unit vector at $(u,i)$
on the entire $X$ leg. For each $u,i,y$, pair the substitution of
$Y_y$ at $y_0$ with the substitution at $(u,z_0)$ of the form
\[
 -\sum_{v:\ f(v)=0}\sum_z S_1((u,i),y,(v,z))\,Z_{v,z}.
\]
All other entries of the two substitutions are zero. Adding these
corrections to the unchanged tensor removes exactly the error blocks.
Each correction has support only on the permitted error pairs. The
same construction applies with reversed flags for $S_2$.

Let $J$ bound the number of local correction terms, a constant.
Expand the corrected $N$-th power as a product of sums. After selection
of the band, terms using more than $d$ corrections vanish individually,
since each corrected position forces a strict flag difference and no
other position reverses it. All retained terms use the same action
on $X$. Thus one power has correction cost $C(U)$ with
\[
 U=\sum_{i=0}^d \binom Ni J^i
       \le z^{-d}(1+Jz)^N\qquad(0<z<1).
\]
For any $\eta>0$, first choosing $z$ small and then $\rho$ small makes
$U\le2^{\eta N}$. The two powers together cost $C(U^2)$.

Use the packet separation of Lemma~\ref{lem:packet} for $m=k^2$ on the
remaining blocks. After separation, their numbers of $P$ factors differ
from $N$ by at most $d$. Change at most $d$ factors in each independent
block to obtain $(PQ)^N$. Indeed, a tensor with coordinate columns on $X$
can simulate any other tensor on the same $X$ with a fixed cost $C(J')$.
Use one pair of substitutions per $X$ coordinate and target $Y$ coordinate
as in the preceding correction. The conversions in different independent
blocks can use the same $C((J')^d)$, since the substitutions on the
small legs can be block diagonal. We have proved
\begin{equation}\label{eq:trade}
 D(s)(PQ)^N B(T)\restr
 D(Q_0T)(S_1 S_2)^N C(V),\qquad
 V=W U^2 (J')^d ,
\end{equation}
where $Q_0$ denotes the number of arrays.

\opening{Returning the copies}
Let $r=\lfloor T/M\rfloor\ge1$ and $h=\lceil T/M\rceil$.
Then $rM\le T<2rM\le 2rL_0s$. Use $B(rM)$ inside $B(T)$ and multiply
\eqref{eq:trade} by $D(2L_0)C(h)$. On the target side, $B(r)C(h)$
supplies $D(r)$ by \eqref{eq:basic}. Hence
\[
 (PQ)^N B(M)D(T)\restr
 (S_1S_2)^N D(T)D(2L_0Q_0) C(Vh).
\]
Choose the small parameters so that $Vh\le 2^{\varepsilon N}$, which
is possible by the bounds on $U,W,T/M$ and by shrinking $\rho$ for
$(J')^d$. The factor $D(T)$ can be completed to $H(T)$ and
$T\le (2^\eta k^2)^N$. The only loss in independent copies is a constant.
This is \eqref{eq:pairY}.
\end{proof}
\section{Polynomial products and local moves}\label{sec:poly}
Indices of polynomial coefficients start at zero. Write
\[
 \OO(a,b)_{xyz}=[y+z=x],\qquad
 \II(a,d)_{xyz}=[x+y=z].
\]
The leg lengths are $(a+b-1,a,b)$ and $(d,a,a+d-1)$, respectively.
An overbar exchanges $Y,Z$, so $\overline{\OO(a,b)}=\OO(b,a)$.
For $s=a+b-1$ define two states
\[
 \RR(a,b)=\OO(a,b)\II(a,s),\qquad
 \LL(a,b)=\OO(a,b)\overline{\II(b,s)} .
\]
Each state has $X$ length $s^2$. We derive three rules, for starting a
state, reducing one of its lengths, and exchanging two states.

\subsection{Starting a state}
\begin{lemma}\label{lem:start}
For $a,b\ge1$ and $s=a+b-1$, in the presence of $2s$ nodes with unit
differences,
\[
 D((2s)^2)\sto\RR(a,b)B(2^2),\qquad
 D((2s)^2)\sto\LL(a,b)A(2^2).
\]
\end{lemma}
\begin{proof}
Take Lagrange polynomials at these nodes and write
$l_{ix}=[U^x]L_i(U)$, $\lambda_i=l_{i,2s-1}$.
Form a shared-$Y$ tensor using $2s$ rank-one terms.
In term $i$ take $u_i^y$ on $Y$, and the following two blocks of
coefficients on $X$ and $Z$.
\[
\begin{array}{c|cc}
 & \text{ordinary block} & \text{second block}\\
\hline
 X & l_{ix} & \lambda_i u_i^x\\
 Z & u_i^z\quad(z<b) & l_{iz}/\lambda_i
\end{array}
\]
Each row block has length $s$ on $X$. Pad the ordinary $Z$ block by
zeros to length $a+s-1$. The diagonal tensors are $\OO(a,b)$ and
$\II(a,s)$ by \eqref{eq:interpolation}. The second row against the
ordinary column vanishes because $x+y+z\le2s-2$. The opposite cross
term may be arbitrary. Both tensors have coordinate columns on $X$.
For $\OO(a,b)$ write each $x$ as $y+z$ in range, and for $\II(a,s)$
take $y=0,z=x$. Pair this tensor with a copy having the two labels
interchanged. Proposition~\ref{prop:pairs} gives the first rule. Exchanging
$Y,Z$ and interchanging $a,b$ gives the second.
\end{proof}

\subsection{An unequal-length packing}
We give the identity used in both moves. It is a step-one version of
the telescoping construction of Pass \cite{pass} with an independent
middle length $d$. Put $s=a+b-1$ and $c=s+d$. Let $F(U)$ have length
$a$. Using $c$ products of $F$ by polynomials of length $b+1$, all
sharing $F$, we produce $c+1$ ordinary products of length $s$ and a
middle product of length $d$, with errors in just one direction.

Let the independent inputs be $P_0,\ldots,P_c$ of length $b$ and $Q$
of length $a+d-1$. Reverse $Q$ to form
$Q^*(U)=\sum_i Q_{a+d-2-i}U^i$, with coefficients outside the range
taken to be zero. Compute
\[
 W_j=F\left(P_j-UP_{j+1}+U^b[U^j]Q^*\right)
       \quad (0\le j<c).
\]
Their shifted sum telescopes to
\begin{equation}\label{eq:tel}
 W=\sum_{j=0}^{c-1}U^j W_j=FP_0-U^c FP_c+U^b FQ^* .
\end{equation}
For $0\le x<d$, the coefficient $[U^{c-1-x}]W$ is $\sum_y F_y Q_{x+y}$.
For ordinary output $i$ take the $s$ coefficients indexed by $0\le x<s$
given by
\[
 [U^{x+i}]\left((W\bmod U^s)-\sum_{j<i}U^j W_j\right).
\]
When $Q=0$ the expression inside parentheses equals $U^i FP_i$, including
at $i=c$. Thus only $Q$ can pollute ordinary outputs and no ordinary input
pollutes a middle output. These are identities of linear substitutions.
In this paragraph the common leg is always the coefficients of $F$.
Transpose the two unshared legs of the same construction with $b,d$
exchanged to get the complementary tensor. The value
$c=a+b+d-1$ is unchanged, and both tensors have $c+2$ diagonal blocks.
The ordinary and middle shapes have exchanged roles and the errors have
reversed direction.

\begin{lemma}[Moves on the two large indices]\label{lem:large}
For $s=a+b-1$ and positive $a,b$,
\begin{align*}
 \RR(a,b+1)B(s^2)&\sto\RR(a,b)B((s+1)^2),\\
 \LL(a+1,b)A(s^2)&\sto\LL(a,b)A((s+1)^2).
\end{align*}
\end{lemma}
\begin{proof}
Use the two packings above with $d=s$, $c=2s$ and $Y$ shared. The
source consists of $\OO(a,b+1)$ and $\II(a,s+1)$ with $c$ copies of each
sharing its own $Y$. The resulting two diagonal shapes $\OO(a,b)$ and
$\II(a,s)$ have a common $X$ length $s$ and the coordinate columns
verified in Lemma~\ref{lem:start}. Thus \eqref{eq:pairY} gives
\[
 \RR(a,b+1)B((2s)^2)\sto\RR(a,b)B((2s+2)^2).
\]
Cancel $B(4)$ by Lemma~\ref{lem:calculus}. The second rule follows by
symmetry.
\end{proof}

\begin{lemma}[Exchange]\label{lem:cross}
If $a,b\ge1$, $k\ge0$ and $s=a+b+k-1$, then
\begin{align*}
 \LL(a,b+k)\RR(a+k,b)\,C((2s-k)^2)
 \ \sto\ \LL(a+k,b)\RR(a,b+k)\,C((2s+k)^2).
\end{align*}
\end{lemma}
\begin{proof}
First fix $s$ and any $u,v\ge1$. In the first packing take $F$ of
length $s$, ordinary length $v$, middle length $u$. Name the common
leg $X$ and take the transposed packing with $u,v$ exchanged. The source
and target in \eqref{eq:pairX} are then related by
\begin{align*}
 \II(u+1,s)\overline{\II(v+1,s)}\,C((s+u+v-1)^2)
 \ \sto\ \II(u,s)\overline{\II(v,s)}\,C((s+u+v+1)^2).
\end{align*}
Indeed, the shared input has length $s$ and the number of source copies
in each packing is $s+u+v-1$. No coordinate-column condition is needed.
Apply the rule for $(u,v)=(a+i,b+i)$ with $i=k-1,\ldots,0$. The net
gain on $C$ telescopes to
\[
 \left(\frac{s+a+b-1+2k}{s+a+b-1}\right)^2
    =\left(\frac{2s+k}{2s-k}\right)^2 .
\]
Carry along the two unchanged factors $\OO(a,b+k)$ and $\OO(a+k,b)$.
Regrouping them with the shortened transposed products gives exactly the
exchanged states.
\end{proof}
\section{A schedule for unequal large sides}\label{sec:schedule}
The large-index moves consume length. Exchanges put the two states in
the right orientations for the next moves and generate the thin index.
It is important that both tasks can be performed on the same schedule.

\begin{proposition}[Finite parameter family]\label{prop:gain}
Let $t,r\ge1$, $h=t+r$ and $J\ge0$. Set $d=2(1+Jh)$ and
\[
 x=d^{2rh},\qquad y=d^{2th},\qquad z=(J+1)^{2tr}.
\]
Over the rings in Section~\ref{sec:sep} with $d$ nodes having pairwise
unit differences,
\begin{equation}\label{eq:gain}
 D(xy)\sto B(x)A(y)C(z).
\end{equation}
\end{proposition}

\begin{proof}
For phase $j$ let $a_j=1+jt$, $b_j=1+jr$, $s_j=1+jh$. Start with
$t$ copies of $\LL(a_j,b_j)$ and $r$ copies of $\RR(a_j,b_j)$,
where copies here and below are tensor factors. Write
\[
 P_j=\left(\LL(a_j,b_j)^t\RR(a_j,b_j)^r\right)^h,\qquad
 U(s)=A(s^{2th})B(s^{2rh}),\qquad V_j=C((j+1)^{2tr}).
\]
We claim the following transition, which will be used from $J$ down
to zero.
\begin{equation}\label{eq:cycle}
 P_{j+1}\,U(s_j)V_j\sto P_j\,U(s_{j+1})V_{j+1}.
\end{equation}

\opening{A cycle of $h$ moves}
Before taking the outer power $h$, assign to the $h$ factors all cyclic
rotations of the word $A^t B^r$. An $A$ letter uses the $\LL$ move,
decreasing $a$ by one. A $B$ letter uses the $\RR$ move, decreasing
$b$ by one. Initially every factor has parameters $(a_{j+1},b_{j+1})$.
The orientation agrees with the first letter. At every step exactly
$t$ factors use $A$ and $r$ use $B$. All have the same new length
$s=s_{j+1}-m$ after $m$ steps. Lemma~\ref{lem:large}, after taking
the outer power $h$, changes the required factor $U(s)$ to $U(s+1)$.
The product of these gains is $U(s_{j+1})$ relative to $U(s_j)$.

At the end of step $m\in\{1,\ldots,h\}$ compare the current letter with
the next cyclic letter. Exactly one factor must change from $\LL$ to
$\RR$ and exactly one from $\RR$ to $\LL$. In the former, the last $m$
letters through the end of the $A$ run contain $\min(m,t)$ letters $A$.
In the latter, the last $m$ letters through the end of the $B$ run contain
$\max(0,m-r)$. Put
\[
 k_m=\min(m,t)-\max(0,m-r).
\]
Thus these two factors are $\LL(a,b+k_m)$ and $\RR(a+k_m,b)$ for
some positive $a,b$ with $s=a+b+k_m-1$. Lemma~\ref{lem:cross} switches
both orientations while preserving the parameters of each path. After
$h$ steps all paths reach $(a_j,b_j)$ and their starting orientations
are restored.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.84cm,y=.52cm,every node/.style={font=\small}]
 \foreach \m in {1,...,5}{
   \node[black] at (\m,.95) {$\m$};
 }
 \node[black,anchor=east] at (.23,.95) {Step $m$};
 \foreach \i in {0,...,4}{
  \node[black,anchor=east] at (.23,-\i) {Path \number\numexpr\i+1\relax};
  \foreach \j in {1,...,5}{
   \pgfmathtruncatemacro{\v}{mod(\i+\j-1,5)}
   \ifnum\v<2 \def\cellcol{black!16}\def\lettername{A}\def\lettercol{black}
   \else \def\cellcol{black!3}\def\lettername{B}\def\lettercol{black}\fi
   \fill[\cellcol] (\j-.46,-\i-.44) rectangle (\j+.46,-\i+.44);
   \node[\lettercol] at (\j,-\i) {$\lettername$};
   \ifnum\v=1 \draw[black,line width=1pt] (\j+.46,-\i-.4)--(\j+.46,-\i+.4);\fi
   \ifnum\v=4 \draw[black,line width=1pt] (\j+.46,-\i-.4)--(\j+.46,-\i+.4);\fi
  }
 }
 \node[black,anchor=east] at (.23,-5.2) {$k_m$};
 \foreach \m/\k in {1/1,2/2,3/2,4/1,5/0}{\node at (\m,-5.2) {$\k$};}
 \node[anchor=west,align=left,text width=4.6cm] at (6.1,-2) {A vertical stroke marks a change of orientation. The gaps in the last row sum to $6=2\cdot3$.};
\end{tikzpicture}
\caption{One cycle with $t=2$ and $r=3$. The final comparison wraps
around to the first column.}\label{fig:sched}
\end{figure}

\opening{The gain on $C$}
For $0\le k\le s$ we have
\[
 \frac{2s+k}{2s-k}\ \ge\ (1+1/s)^k .
\]
Indeed, the ratio of the left sides at $k+1$ and $k$ equals
$1+4s/((2s+k)(2s-k-1))\ge1+1/s$ for $0\le k<s$.
Here $k_m\le h-m\le s$ and $s\le (j+1)h$. By Bernoulli's inequality,
\[
 \left(\frac{2s+k_m}{2s-k_m}\right)^{2h}
 \ge \left(1+\frac{h}{s}\right)^{2k_m}
 \ge \left(\frac{j+2}{j+1}\right)^{2k_m}.
\]
The sum of the gaps is $tr$. Indeed, $k_m$ counts pairs
$(u,v)\in\{1,\ldots,t\}\times\{1,\ldots,r\}$ with $u+v=m+1$.
Lemma~\ref{lem:cross} and the gain rule of Section~\ref{sec:calc} now give the factor
$V_{j+1}$ relative to $V_j$. This proves \eqref{eq:cycle}.

\opening{Initialization and completion}
Since $P_0=U(1)=V_0=1$, composing the cycles and cancelling the
intermediate factors yields $P_J\sto U(s_J)V_J$. At the start,
Lemma~\ref{lem:start} gives
$D(d^{2h^2})\sto P_J U(2)$. Combining gives
$D(d^{2h^2})\sto U(2s_J)V_J$, as required.
\end{proof}
\section{Obtaining actual formulas}\label{sec:finish}
All preceding arrows were shorthand for finite inequalities such as
\eqref{eq:flow}. We now bound the rank after paying for every factor
on the source side.

\begin{lemma}[Discharging the auxiliary tensor]\label{lem:finish}
Suppose \eqref{eq:gain} holds, with $x\le2^a$, $y\le2^b$, $z=2^c$,
for positive integer dimensions and nonnegative integers $a,b,c$.
There are constants $G,R_1,V,W$ with $G\ge1$ such that for every integer
$i\ge0$ there are positive dimensions $S,T$ satisfying
\begin{align*}
 S&\le V\,2^{(a+51)Gi},& T&\le W\,2^{(b+51)Gi},\\
 \rank_R\MM{S}{T}{2^{cGi}}&\le R_1 ST.
\end{align*}
These constants are uniform over all nonzero commutative $R$ in which
$2$ or $3$ is a unit, even without the node assumption on $R$.
\end{lemma}
\begin{proof}
Obtain the fixed number of nodes needed in \eqref{eq:gain} in a bounded
finite free extension from Lemma~\ref{lem:roots}. First work there.
Use $\varepsilon=1$ in \eqref{eq:flow} and let $K,G,N_0$ witness the
arrow, taking $G$ to be an integer. Set $N=N_0+i$, $P=B(x)A(y)C(z)$.
For some $v\le G^N$, $u\le2^N$,
\[
 P^N H(v)\restr D((xy)^N)H(v)D(K)C(u).
\]
Applying this restriction $G$ times with the same copy of $H(v)$ gives
\begin{equation}\label{eq:repeat}
 P^{GN}H(v)\restr D((xy)^{GN})H(v)D(K^G)C(u^G).
\end{equation}
This follows by induction, carrying along the other factors each time.

A second copy of $H(v)$ allows us to use every large-index factor on both
sides of \eqref{eq:repeat}. In fact,
\[
 B(v^3)A(v^3)\restr H(v)^2\restr D(v^6)C(v^2).
\]
For the left inequality convert one diagonal to each of $A(v),B(v)$
and discard $C(v^2)$. For the right use \eqref{eq:basic}. Put
$L=v^2u^G$, $B_0=L^{16}$. Tensor \eqref{eq:repeat} with
$H(v)B(B_0)A(B_0)$. On the source side, the entire factor $C(L)$
combines with $B(B_0)A(B_0)$ at cost $E B_0^2$ by Lemma~\ref{lem:aux}.
The target consequently has dimensions
\[
 S=x^{GN}v^3 B_0,\qquad T=y^{GN}v^3 B_0,\qquad z^{GN},
\]
and length at most $K^G E ST$. In particular the potentially large
factor $v^6$ is included in $ST$. Since $v\le 2^{GN}$ and $u^G\le2^{GN}$,
\[
 v^3B_0=v^{35}u^{16G}\le 2^{51GN}.
\]
The fixed contribution of $N_0$ gives $V,W$. Reduce the width to $2^{cGi}$.

Finally, over a free extension of rank $e$ with $1$ in its basis, a
formula of length $D$ for the base tensor descends to length at most
$e^2 D$. Expand the first two linear forms of each term on the basis and
project the last factor times the two basis elements onto the coordinate
of $1$. This recovers the coefficient identity over $R$ and costs a
bounded factor here.
\end{proof}

\begin{proposition}[Two power bounds]\label{prop:tradeoff}
For fixed $\alpha,\beta\ge0$ with $\alpha+\beta<1$, there is a constant $K$
such that $w\le m^\alpha$ and $w\le n^\beta$ imply an integer formula of
length at most $Kmn$ for all positive $m,n,w$.
\end{proposition}
\begin{proof}
Choose positive integers $t,r$ with
$\alpha<t/(t+r)$ and $\beta<r/(t+r)$. This is possible by density
of the rationals. With $h=t+r$, choose $J=2^p-1$ in
Proposition~\ref{prop:gain}. The parameters of Lemma~\ref{lem:finish}
can be taken to be
\[
 a=(p+h+1)2rh,\quad b=(p+h+1)2th,\quad c=2ptr,
\]
since $2(1+Jh)\le 2^{p+h+1}$. As $p$ grows,
$c/(a+51)\to t/h$ and $c/(b+51)\to r/h$. Fix $p$ large enough that
$\alpha(a+51)\le c$ and $\beta(b+51)\le c$.

First work over either $\Z[1/2]$ or $\Z[1/3]$. Put
$A_0=2^{(a+51)G}$ and $B_1=2^{(b+51)G}$, and take
\[
 i=\min\left\{\lceil\log_{A_0}m\rceil,\ \lceil\log_{B_1}n\rceil\right\}.
\]
Whichever side realizes the minimum, its power bound gives
$w\le2^{cGi}$. The dimensions of Lemma~\ref{lem:finish} satisfy
$S\le VA_0m$ and $T\le WB_1n$. Tile the $m$ rows and the $n$ inner
indices independently, padding the last blocks by zeros and adding
the partial sums in each output block. The cost is at most
\[
 R_1 ST\lceil m/S\rceil\lceil n/T\rceil
       \le R_1(VA_0+1)(WB_1+1)mn.
\]

For $q=2,3$ clear denominators in each of the three coefficient arrays
of the formula over $\Z[1/q]$. This gives an integral decomposition of
$q^{e_q}\MM{m}{n}{w}$ at unchanged length. Choose integers $u,v$ with
$u2^{e_2}+v3^{e_3}=1$. Multiply the output arrays by $u,v$ respectively
and concatenate the terms. The length at most doubles, and the
coefficient identity is over $\Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:powers}]
Put $x_0=\log_m w$, $y_0=\log_n w$. Under \eqref{eq:log} these are
nonnegative with $x_0+y_0\le\delta$. Choose an integer $k>2/(1-\delta)$.
The finite list of pairs
\[
 (\alpha_i,\beta_i)=(i/k,(k-1-i)/k),\qquad 0\le i<k ,
\]
covers the region by coordinatewise domination. Indeed take
$i=\lfloor kx_0\rfloor+1$. Then $x_0\le\alpha_i$ and
$y_0\le\beta_i$. Use the largest of the constants in
Proposition~\ref{prop:tradeoff} for these pairs. The lower bound was
proved in Section~1.

For the power dimensions apply Proposition~\ref{prop:tradeoff} with
$\alpha=z/x$, $\beta=z/y$ to the two ceiling dimensions and
$\lfloor N^z\rfloor$ columns. At most two tiles cover
$\lceil N^z\rceil$, and the two large ceilings cost at most a factor
four. The square case with width bounded by $N^\alpha$ follows directly
by taking the pair $(\alpha,\alpha)$.
\end{proof}

\opening{An application to all pairs}
Interchange the first and third legs and reindex. The same rank bound
produces all $mn$ inner products between $m$ vectors and $n$ vectors
of length $w$ under \eqref{eq:log}. Over the reals this gives all
pairwise squared Euclidean distances by the identity
$\|u-v\|^2=\|u\|^2+\|v\|^2-2\langle u,v\rangle$.
The norms use $(m+n)w\le 2mn$ additional squares. Thus the total
number of products of data-dependent quantities is at most
$(C_\delta+2)mn$.
\section{The cost of the first linear map}\label{sec:first}

A rank bound by itself gives no useful upper bound on the cost of the
linear maps in \eqref{eq:formula}. We first make the map on the
largest leg fast. The next section explains how to pay for both of
the other maps without knowing anything about their entries.

\subsection{Charging a restriction}
A linear program may add two earlier values or multiply an earlier
value by a fixed scalar. Inputs and zero are always available.
Values may be used any number of times. For a tensor $S$, let $|S|_X$
denote the number of its $X$ variables. In a restriction $T\restr S$
the first encoder goes from the variables of $T$ to those of $S$.
Call a cost $b$ admissible if
\[
 |T|_X\le |S|_X,\qquad
 \text{the first encoder uses at most } b\,|S|_X \text{ linear gates}.
\]
Reindexing, filling with zeros and duplicating a wire cost zero.
Admissible costs add under composition. They also add under tensor
product. Indeed, to apply two maps on separate coordinates, do the
first on each slice and then the second on each resulting slice.
The number of slices on the unused coordinate never exceeds its final
length. In a direct sum, a common admissible cost suffices for every
summand. Exchanging $Y$ and $Z$ leaves the cost unchanged.

For the rest of this section we strengthen \eqref{eq:flow} by requiring
admissible cost at most $P N$ for a constant $P$ subject to the same
uniformity as $K,G$. The preceding observations prove all the closure
rules in Lemma~\ref{lem:calculus} for this version, provided a fixed
initial restriction respects the inequality of $X$ lengths. A fixed
matrix has constant admissible cost even if it is dense. Its $N$-th
power therefore costs $O(N)$ in this measure.

\subsection{The auxiliary product}
\begin{lemma}\label{lem:zeta}
The restriction of Lemma~\ref{lem:aux} has admissible cost
$O(1+\log L)$.
\end{lemma}
\begin{proof}
Identify the five possible local pairs $(i,j)$ on $X$ with letters
$0,1,2,3,4$ in the order $00,01,02,11,12$. The chosen inputs inject
into words of weight $m$ on these letters. Initialize their positions
with the inputs and all other positions with zero. In each coordinate
the five forms in Section~\ref{sec:aux} apply the map
\[
 (v_0,v_1,v_2,v_3,v_4)\longmapsto
 (-v_0,v_1+v_0,v_2+v_0,v_3+v_0,v_4+v_0).
\]
Process one coordinate at a time, using the values from the preceding
stage. A position of weight less than $m$ remains zero, since it reads
only positions of at most its own weight. The remaining $P$ positions
cost at most $P$ gates per stage. This also proves the length inequality,
by the initial injection. There are $M=O(1+\log L)$ stages. Exchanging
the two large dimensions permutes the large input. Taking the product
of the two formulas and tiling give the claim.
\end{proof}

\subsection{Fast interpolation on two grids}
\begin{lemma}\label{lem:fft}
In Lemma~\ref{lem:scalar} the $X$ encoder can be chosen with
$O_{m,\eta}(N R_0)$ gates for each internal $X$ coordinate, with $M\le R_0$.
\end{lemma}
\begin{proof}
Take $d$ to be the least power of $q$ with $d^{\ell+1}\ge M$. Set
$p=qd$ and use the extension of Lemma~\ref{lem:roots} with defining
polynomial $1+U^d+\cdots+U^{(q-1)d}$, basis $1,a,\ldots,a^{L-1}$
and $L=(q-1)d$. Choose $2d$ nodes $a^{r_i}$, with
\[
 r_g=qg,\qquad r_{d+g}=qg+1\quad(0\le g<d).
\]
These exponents are distinct modulo $p$. The Lagrange polynomial for
the first grid at index $g$ satisfies
\[
 dL_g(U)=\sum_{j=0}^{d-1} a^{-qgj}U^j.
\]
To check it, evaluate at $a^{qk}$. For $k\ne g$ the geometric sum
vanishes since the ratio minus one is a unit. For $k=g$ it is $d$.
The scalar $d$ is invertible.

Represent an extension value by a vector of $p$ base elements whose
evaluation at $a$ gives that value. A basis vector of coefficients is
padded by zeros. Multiplication by $a^u$ is cyclic shift by $u$, hence
costs no gates. Write $\mathcal F(v)_i=\sum_{j<p}a^{ij}v_j$.
One transform on $p$ such vectors costs $O(p^2\log p)$ base additions.
Indeed, in a transform of length $qD$ with root $\omega$, first
transform the $q$ subsequences $v_{qj+b}$ at root $\omega^q$.
At output $i$ take component $i\bmod D$ of each result, shift by the
power corresponding to $\omega^{ib}$, and add. This is the radix-$q$
recursion, with $O(p)$ additions per output per level.

To apply $(L_g(a^{r_i}))_{i,g}$, put the $g$-th input at position
$-qg\bmod p$ and zero elsewhere. Transform, keep positions $0,\ldots,d-1$,
zero the others, and transform again. Read positions $r_i$ and multiply
by $d^{-1}$. This is the displayed formula for $L_g$. Applying it on
each of the $\ell$ axes costs
\[
 O\bigl(\ell\,p(2d)^\ell\log p\bigr)
\]
base gates. In each axis there are at most $(2d)^{\ell-1}$ lines,
and $p\le3d$.

There is no need to reduce the final vectors to basis coordinates.
In the packing argument of Lemma~\ref{lem:scalar}, write
$e_{ig}B_k=\sum_{r<p}v_r a^r$ using the actual result of the transform
and use $v_r$ as the encoding coefficient at $(i,r)$. In the second
decoder replace $B_r$ by $a^r$. Summation still gives exactly the same
coordinate. The location count is now $R_0=p(2d)^\ell$, the slot
count is still $L$, and $Ld^\ell\ge M$. Since $d^{\ell+1}\le q^{\ell+1}M$,
the rate estimates of Lemma~\ref{lem:scalar} change only by constants.
Finally $\log p=O_{m,\eta}(N)$.
\end{proof}

\begin{proposition}[Geometric dimensions]\label{prop:core}
For $\alpha,\beta\ge0$ with $\alpha+\beta<1$ there are positive integers
$A,B,C,D_0$ with
\[
 C\le\min(A,B),\qquad \alpha(A+1)\le C,\qquad\beta(B+1)\le C
\]
such that for every integer $h\ge0$ the dimensions
\[
 x=2^{Ah},\qquad y=2^{Bh},\qquad z=2^{Ch}
\]
admit an integer formula of length $R=D_0xy$ whose first encoder
has $O((h+1)R)$ gates.
\end{proposition}
\begin{proof}
We check the cost through the argument for
Proposition~\ref{prop:gain}. In \eqref{eq:packet} the first encoder
sends each variable to copies at permuted addresses. In \eqref{eq:pairY}
the corrections and changes of shape all act on $Y,Z$ with a common
action on $X$. Restricting to the band is zero padding in the encoder.
The independent blocks can permute the factors by wiring. All these
operations have cost zero. The one large map in \eqref{eq:pairX} is
covered by Lemma~\ref{lem:fft}. The elementary restrictions in
\eqref{eq:basic} preserve or increase the number of $X$ coordinates.

The seed of Lemma~\ref{lem:start} has $2s$ inputs on $X$ for $2s$ terms.
In the move with shared $Y$ put $d=s$ and $c=2s$. The first packing
uses $c$ blocks of $X$ length $s+1$ and gives $c+1$ ordinary blocks
and one middle block, all of length $s$ on $X$. In the transposed
packing, $X$ comes from the polynomial inputs in the packing with
$b,d$ exchanged. Its $c+1$ ordinary inputs have length $s$ and its
middle input has length $a+b-1=s$. Both comparisons therefore use
$(c+2)s=c(s+1)$. In the move with shared $X$ the common
leg is unchanged. Thus the fixed initial maps and the finite schedule
give the strengthened \eqref{eq:flow}.

In Lemma~\ref{lem:finish} the $G$ applications have admissible cost
$O(N)$ in total, as does the auxiliary product since
$L\le2^{3GN}$. In a free extension of fixed rank $e$, represent each
wire by its $e$ coordinates. Each scalar gate costs at most $2e^2$
base gates by dense multiplication, and each sum at most $e$.
The input coordinates are copies or zeros because the basis contains
$1$. Duplicating output coordinates to index the $e^2$ terms of the
descent takes no gates.

Choose $p\ge1$ in Proposition~\ref{prop:tradeoff} large enough that
$\alpha(a+52)\le c$ and $\beta(b+52)\le c$. Set
\[
 A=(a+51)G,\qquad B=(b+51)G,\qquad C=cG.
\]
These satisfy the required inequalities. Apply Lemma~\ref{lem:finish}
at $i=h$. Tile $x$ and $y$ using its dimensions $S\le Vx,T\le Wy$.
The number of terms is bounded by $R_1(V+1)(W+1)xy$ and the first
encoder costs $O(h+1)$ per term. The two localizations can use the same
bounds. Pad by zero terms if necessary.

For clarity, clearing denominators preserves this cost. On each wire
of the first encoder over $\Z[1/q]$, keep the integer form obtained by
multiplying the wire by $q^j$ for a suitable $j\ge0$. For a sum, raise
the two exponents to their maximum by scaling and add. For a scalar
$u/q^b$, multiply by $u$ and increase the exponent by $b$.
One last scaling per output makes all the exponents equal. Clear the
other two arrays directly. The B\'ezout coefficients of
Proposition~\ref{prop:tradeoff} affect only the output array.
Concatenation now gives the claimed integer formula.
\end{proof}
\section{Paying for all three maps}\label{sec:total}

\begin{proposition}\label{prop:total}
Under the hypotheses of Proposition~\ref{prop:tradeoff} there is a
formula of length $O(mn)$ in which the first encoder costs
$O(mn\log(2w))$ gates. The second encoder and the output map cost
$O(mn)$ gates each. All constants depend only on $\alpha,\beta$.
\end{proposition}
\begin{proof}
Use $A,B,C,D_0$ from Proposition~\ref{prop:core}. Fix any integer
$t\ge A+B$ and choose the scale
\[
 h=\left\lceil\frac{\log_2 w}{Ct}\right\rceil,\qquad
 x=2^{Ah},\quad y=2^{Bh},\quad z=2^{Ch},\quad p=2^{th}.
\]
We have $z^t\ge w$. There are integers $i,j\ge p$ such that
\begin{equation}\label{eq:extra}
 m\le x^t i\le (1+2^{(A+1)t})m,\qquad
 n\le y^t j\le (1+2^{(B+1)t})n.
\end{equation}
Indeed, $\log_2 w\le\alpha\log_2 m$ gives
$(A+1)th\le\log_2 m+(A+1)t$. Take
$i=p\lceil m/(x^tp)\rceil$ and similarly for $j$.

Tensor $t$ copies of the formula in Proposition~\ref{prop:core} with
the ordinary product $\MM{i}{j}{1}$. Its $ij$ terms use the first
input unchanged, copy the second input along the $i$ rows, and sum
along the $j$ inner indices. The resulting formula has dimensions
$(x^ti,y^tj,z^t)$ and length
\begin{equation}\label{eq:terms}
 H=R^tij=D_0^t(x^ti)(y^tj)=O(mn).
\end{equation}
A zero extension of each input and selection of the desired outputs
recover the requested dimensions for free.

Write $E_X,E_Y,E_Z$ for the two encoders and the decoder of a single
copy. Their matrix sizes are $R\times xy$, $R\times yz$ and $xz\times R$.
Both $yz$ and $xz$ are at most $xy\le R$. In a tensor power, apply
one factor at a time. There are at most $R^{t-1}$ slices for any factor.
The cost for $E_X^{\otimes t}$ is thus $O(t(h+1)R^t)$, and the cost for
each of $E_Y^{\otimes t},E_Z^{\otimes t}$ is at most $2tR^{t+1}$,
even with dense computation on a slice.

The order in which we use the last factor is important.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Leg & First operation & Second operation & Gate bound\\
\midrule
$X$ & Apply $E_X^{\otimes t}$ on $ij$ slices & Keep each result &
 $O(t(h+1)H)$\\
$Y$ & Apply $E_Y^{\otimes t}$ on $j$ slices & Copy to $i$ rows &
 $2tjR^{t+1}$\\
$Z$ & Sum over $j$ & Apply $E_Z^{\otimes t}$ on $i$ slices &
 $H+2tiR^{t+1}$\\
\bottomrule
\end{tabular}
\end{center}
Since $R=D_0\,2^{(A+B)h}\le D_0 p\le D_0\min(i,j)$, both of the last
two bounds are $O(H)$. This is why we reserved one unit in each
large exponent. Finally $h+1=O(\log(2w))$.
\end{proof}

\begin{lemma}[Transposition]\label{lem:transpose}
If an integer matrix with $r$ rows can be applied in $s$ linear gates,
its transpose can be applied in at most $2s+r$ linear gates.
\end{lemma}
\begin{proof}
Start with one weight for each output, and visit gates in reverse
order. Sum the weights arriving at a gate. At an addition, send that
sum to both predecessors. At a scaling, multiply it by the scalar and
send it to the predecessor. Drop requests at zero and sum the weights
at each input. The pairing of forward signals with backward weights is
preserved at each step, so the result is the transpose. Charge one
addition per weight when merging, even for the first weight. Initially
there are $r$ weights. An addition introduces two more. A scaling
introduces one and uses one scalar gate. The bound follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arithmetic}]
Use Proposition~\ref{prop:total} for the same finite cover by pairs
$(\alpha,\beta)$ used in the proof of Theorem~\ref{thm:main}.
To put the thin dimension in the middle, exchange the first and third
tensor legs. Transpose the first encoder and the output map, and
permute the two indices of the second input. Lemma~\ref{lem:transpose}
shows that the logarithmic work now lies on the output leg alone.
The identity is an equality of integer coefficients of ordered
monomials, so the first input can still be multiplied on the left
over a noncommutative ring. More generally the multiplication gates can
be replaced by evaluations of any biadditive pairing of abelian groups.

For the square case take $(\alpha,\alpha)$ directly. The inner products
in Section~\ref{sec:finish} now cost $O(mn\log(2w))$ operations in total.
Forming both lists of squared norms and combining them with the inner
products costs $O(mn)$ more.
\end{proof}
\section{Word circuits and exact intersection sizes}\label{sec:packed}

For the product with thin inner dimension we can evaluate several rows
of a circuit from Theorem~\ref{thm:arithmetic} in parallel.
A word circuit here is a straight-line program
with two specified binary operations on words and constant words.
It has no instruction for scaling by an arbitrary integer. Its size
counts binary gates. We separately charge one transfer for each lane
of the inputs and output, including copies and padding. The circuit
and its constants may depend on the dimensions and the ring.

\begin{lemma}[Grouping rows]\label{lem:group}
Assume \eqref{eq:log}. Write $L_x=1+\lceil\log_2 x\rceil$ for
positive integers $x$. For any $1\le b\le L_m$, there exists $k$ with
\[
 m\le kb\le O_\delta(m),\qquad w\le\min(k,n),
\]
such that one circuit for $\MM{k}{w}{n}$ works over all rings
with identity. For its number $P$ of bilinear products and total
gate count $G$,
\begin{equation}\label{eq:packedcost}
 bP=O_\delta(mn),\qquad bG=O_\delta(mn L_w),\qquad
 b(kw+wn+kn)=O_\delta(mn).
\end{equation}
Evaluating this circuit over $b$ parallel copies of a ring gives
every entry of the product of shape $\MM{m}{w}{n}$.
\end{lemma}
\begin{proof}
Take a rational $\rho$ with $\max(0,\delta)<\rho<1$. Put
\[
 k=\max\{\lceil m^\rho\rceil,\lfloor m/b\rfloor+1\}.
\]
Since $b\le L_m=O_\rho(m^{1-\rho})$, the bound on $kb$ follows.
Writing $\alpha=\log_m w$, $\beta=\log_n w$, we have
$w\le k^{\alpha/\rho}$ and
$\alpha/\rho+\beta\le\delta/\rho<1$. In particular $w\le k,n$.
Apply Theorem~\ref{thm:arithmetic} at this new shape. Multiplication
by $b$ gives the first two estimates in \eqref{eq:packedcost}.
The third follows from $kw+wn+kn\le3kn$.

Map row $i$ to the pair $(\lfloor i/b\rfloor,i\bmod b)$.
Put its entries in that row group and lane, filling empty positions
with zeros. Replicate the right input in every lane. In the product
ring all operations act independently on the lanes. Reading the
specified lane of the appropriate output group therefore recovers
exactly the dot product for row $i$.
\end{proof}

\begin{theorem}[Finite alphabets]\label{thm:words}
Under \eqref{eq:log}, the product with thin inner dimension over
any fixed nonzero finite ring with identity admits a word circuit
with $O_{\delta,Q}(mn)$ gates and lane transfers, where $Q$ is the ring size. Two lookup tables of
$O_Q(\sqrt m)$ entries each suffice. Over $\F_2$ there is such a circuit
using only bitwise XOR and AND, without tables.
\end{theorem}
\begin{proof}
For ring size $Q$, take $b=1+\lceil\log_{Q^4}m\rceil$ and $U=Q^b$.
Then $b\le L_m$, $L_w\le (4\lceil\log_2 Q\rceil+1)b$ and
$U^4\le Q^8m$. Encode a tuple of $b$ elements by any bijection
with $[U]$. The two tables on $[U]^2$ return the codes of the
coordinatewise sum and ordered product. Each fixed integer in a
scaling gate is replaced by the code of the corresponding constant
tuple, using the image of that integer in the ring. This translates
the circuit of Lemma~\ref{lem:group} gate for gate and preserves its
values under the encoding. For $\F_2$ take $b=L_m$ and encode lanes
by individual bits. The two operations are then precisely XOR and AND.
\end{proof}

For $N>1$ and two lists of $N$ subsets of $[w]$ with $w\le N^\alpha$ for fixed
$0\le\alpha<1/2$, the binary circuit tells whether each intersection
has odd size. An even intersection can be nonempty. The next result
reports the actual cardinalities in a smaller range.

\begin{theorem}[Counting intersections]\label{thm:count}
Fix an integer $D\ge1$. Suppose $N>1$, $w\ge1$ and
\begin{equation}\label{eq:count}
 w^4\le N,\qquad (w+1)^{2L_w}\le N^D.
\end{equation}
Given the incidence arrays of two lists of $N$ subsets of $[w]$,
all $N^2$ intersection sizes can be computed by a word circuit with
two lookup tables. Counting the gates, transfers and table entries
together, the cost is $O_D(N^2)$. Each table has at most $4N$ entries.
This includes $N=2^{s^2}$ and $w=2^s$ for every integer $s\ge4$
with the same $D=4$.
\end{theorem}
\begin{proof}
Set $q=w+1$ and $b=\max(1,\lfloor L_w/D\rfloor)$. Use the ring
$\Z/q\Z$. The dot product of two incidence vectors equals the size
of their intersection modulo $q$. Its representative in $[q]$ is the
exact size because at most $w$ items occur.

Each table has $(q^b)^2$ entries. For $L_w\ge D$, raising this
quantity to the power $D$ gives at most $N^D$. Otherwise the table
has $q^2\le4w^2\le4N$ entries. In either case $L_w\le2Db$.
By $w^4\le N$ we can take $\delta=1/2$ in Lemma~\ref{lem:group}.
The estimates \eqref{eq:packedcost} now give the bound on gates and
transfers. For the stated example, $2(s+1)^2\le 4s^2$ and $4s\le s^2$.
\end{proof}
\section{Formal statements and scope of verification}\label{sec:verification}

The Lean project \code{ThinPower} uses the finite-tensor
definitions in CSLib Frontier \cite{cslib}, the formalization of
K.~Lee \cite{lee} and Mathlib. The table lists selected declarations
relative to the namespace \code{ThinPower}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical statement & Lean declaration\\
\midrule
Integer auxiliary formula & \code{Integral.aux_int}\\
Recovery by packet translations & \code{Labels.code_step}\\
Two triangular splittings & \code{Half.pairedY}, \code{Half.pairedX}\\
Local moves & \code{Half.stepY}, \code{Rect.xstep}\\
Finite family \eqref{eq:gain} & \code{Rect.formula_gain}\\
Two-sided rank bound \eqref{eq:log} & \code{rank_mm_log}\\
Power dimensions with ceilings & \code{rank_mm_exponents}\\
Integer coefficients over all rings & \code{universal_formula}\\
\midrule
Trimmed auxiliary transform & \code{Linear.Trim.fast}\\
Fourier transform and grid & \code{Linear.Fourier.transform}, \code{Half.scalar_rate}\\
First encoder at geometric sizes & \code{Linear.core}\\
Costs on the three legs & \code{Linear.tradeoff}\\
Compiling a linear program & \code{Linear.Fast.program}\\
Transposition & \code{Linear.Fast.transpose}\\
Biadditive pairings & \code{universal_circuit}\\
Total gates, thin right side & \code{arithmetic_mm}, \code{arithmetic_half}\\
Total gates, thin inner dimension\qquad & \code{arithmetic_middle}, \code{arithmetic_all_pairs}\\
Squared distance identity & \code{squared_distances}\\
\midrule
Row grouping and recovery & \code{Packing.compress}, \code{Packing.recover}\\
Bitwise circuit & \code{Packing.xor_and}\\
Finite-ring tables & \code{Packing.lookup}\\
Intersection parities & \code{Packing.odd_intersections}\\
Exact intersection sizes & \code{Packing.exact_intersections}\\
Example $N=2^{s^2}$, $w=2^s$ & \code{Packing.count_example}\\
\bottomrule
\end{tabular}
\end{center}

\opening{What is checked}
The rank statements use an equality of tensor coefficients.
\code{CheckFormula.lean} spells it out as a sum of products of linear
forms for arbitrary inputs. The arithmetic statements use a second
description. A wire may read zero, an input or a previous register.
The type of each instruction enforces that every register read has
already been defined. A \code{Circuit} consists of three such programs
and one layer of ordered products. The cost is the sum of the three
program lengths and the number of products. In \code{CheckCircuit.lean}
both the gate count and matrix equality are expanded. The programs are
quantified before the ring and its input arrays.

The Lean development formalizes the rank and arithmetic circuit bounds
of Theorems~\ref{thm:main} and~\ref{thm:arithmetic}, including the
square and transposed cases. The choice of parameters can differ
from the estimates in the text. Fixed integer scalings cost one gate.
In Section~\ref{sec:packed} the formal statements describe circuits
with two binary word operations, including the table sizes or the
concrete \code{BitVec} operations, and charge the individual input
and output lanes. The file \code{CheckWord.lean} expands the count
and exhibits the exponent $49/100$ in the intersection parity result.

The circuit bounds exclude setup, generation of constants and machine running time.

\opening{Reproducibility}
In Lean 4.37.0-rc2 the 26 exported theorems and their dependencies
use only \code{propext}, \code{Classical.choice}
and \code{Quot.sound} as axioms. The uncompressed
proof export from \texttt{./verify.sh -{}-export} has SHA-256 digest
\par\nobreak\smallskip
{\centering\footnotesize\ttfamily
e9bd7ea64f1267f3659cfc15eeb8def5b740f69ccec5ab12fd6a6f5ac52554b0\par}

\opening{Acknowledgments}
The formalization uses the fixed-weight identity and parameter estimates
of K.~Lee \cite{lee}. The restriction of scalars argument adapts the
corresponding field proof in CSLib Frontier \cite{cslib}.

\opening{Use of generative AI}
OpenAI Codex developed the argument, wrote the Lean formalization and
the manuscript, and ran the automated checks.

\end{document}